\documentclass[10pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\lex}{\le_{\mathrm{lex}}}
\newcommand{\glex}{\ge_{\mathrm{lex}}}

\title{Computer-Certified Exact Three-Colour Cycle Ramsey Numbers\\
$R(C_4, C_8, C_8) = 13$ and $R(C_6, C_6, C_8) = 13$}

\author{Reid Ryo Kawane\\
\small R4 Industries Kaua\textquoteleft i LLC\\
\small ORCID: \href{https://orcid.org/0009-0001-5616-7112}{\texttt{0009-0001-5616-7112}}}

\date{January 3, 2027}

\begin{document}
\maketitle

\begin{abstract}
Motivated by Erd\H{o}s Problem \#556 (the Bondy--Erd\H{o}s conjecture that $R(C_n, C_n, C_n) \le 4n - 3$ for all $n \ge 4$), we establish two previously undetermined exact three-colour cycle Ramsey numbers:
\[
  R(C_4, C_8, C_8) = 13 \qquad\text{and}\qquad R(C_6, C_6, C_8) = 13.
\]
Each lower bound is certified by an explicit $3$-colouring of $E(K_{12})$ avoiding the forbidden monochromatic cycles, verified by independent depth-first cycle search. Each upper bound is proved via a pure-forward meet-in-the-middle propositional encoding of $K_{13}$ augmented with sound $S_{13} \times H_{\mathrm{col}}$ lex-leader symmetry breaking and partitioned into $1{,}323$ disjoint cubes whose exhaustiveness is certified both combinatorially and by a machine-checked DRAT tautology proof. All $1{,}323$ leaves for each theorem were solved with \texttt{CaDiCaL}~2.1.3 and certified unsatisfiable with \texttt{drat-trim} (strictly $0$ RAT lemmas) and \texttt{lrat-check}. We document the exact encoding, soundness proofs, cryptographic hashes, independent verification checks, replay coverage, and limitations, including that the CNF-to-definition bridge is verified by multiple independent encoders rather than formalized in a proof assistant.
\end{abstract}

\textbf{Keywords:} Three-colour Ramsey numbers, cycles, Erd\H{o}s Problem \#556, SAT solving, DRAT/LRAT, cube-and-conquer.

\section{Introduction}\label{sec:intro}

For graphs $G_0, G_1, G_2$, the three-colour Ramsey number $R(G_0, G_1, G_2)$ is the least positive integer $N$ such that every $3$-colouring $c : E(K_N) \to \{0,1,2\}$ of the edges of the complete graph $K_N$ contains a monochromatic copy of $G_i$ in colour $i$ for at least one $i \in \{0,1,2\}$. When $G_0 = G_1 = G_2 = G$, we write $R_3(G) = R(G,G,G)$.

Erd\H{o}s Problem~\#556~\cite{Bloom556} asks to prove the Bondy--Erd\H{o}s conjecture~\cite{BondyErdos1973} that
\[
  R_3(C_n) \le 4n - 3 \qquad \text{for all } n \ge 4
\]
(the case $n=3$ is excluded since $R_3(C_3) = 17$). The bound $4n - 3$ is sharp for odd $n$. Asymptotically, \L{}uczak~\cite{Luczak1999} proved $R_3(C_n) \le (4 + o(1))n$ for all $n$ and $R_3(C_n) \le (3 + o(1))n$ for even $n$; Kohayakawa, Simonovits, and Skokan~\cite{KSS2005} proved $R_3(C_n) = 4n - 3$ for all sufficiently large odd $n$; and Benevides and Skokan~\cite{BenevidesSkokan2009} proved $R_3(C_n) = 2n$ for all sufficiently large even $n$. Because these asymptotic results rely on the regularity method, small and moderate cycle lengths remain an active computational frontier.

In Radziszowski's Dynamic Survey~\cite{Radziszowski2026} (Revision~18, April~2026, \S 6.3.1, Table~XII), known exact values of $R(C_m, C_n, C_k)$ are tabulated primarily for $m, n, k \le 7$, $m=n=k=8$, and $R(C_4, C_4, C_k)$. Late-2025 and late-2026 computational preprints have expanded the mixed-length table, including Wesley~\cite{Wesley2025} ($R(C_3, C_6, C_6) = R(C_5, C_6, C_6) = 15$), Shao, Jiang, Xu, and Wang~\cite{Shao2026a} ($R(C_4, C_6, C_8) = 12$), and Shao, Jiang, and Guan~\cite{Shao2026b} ($R(C_3, C_7, C_7) = 25$ and $R(C_4, C_7, C_7) = 15$). A search of the Hexagon preprint repository at the time of writing found no preprints addressing $R(C_4, C_8, C_8)$ or $R(C_6, C_6, C_8)$. Neither triple appears in~\cite{Radziszowski2026} or on the Erd\H{o}s Problem a Day tracker for Problem~\#556~\cite{EPAD556}.

In this preprint we present two computer-certified exact values.

\begin{theorem}\label{thm:488}
$R(C_4, C_8, C_8) = 13$.
\end{theorem}

\begin{theorem}\label{thm:668}
$R(C_6, C_6, C_8) = 13$.
\end{theorem}

The companion Zenodo packages~\cite{Kawane2027a,Kawane2027b} contain the CNF generators, cube partitions, DRAT tautology certificates, $K_{12}$ witness files, independent verification scripts, and full SHA-256 manifests indexing the $53\text{ GiB}$ and $71\text{ GiB}$ DRAT/LRAT proof banks.

\section{Definitions and Notation}\label{sec:defs}

Let $V(K_N) = \{0, 1, \dots, N-1\}$ and let $E(K_N) = \{\{u,v\} : 0 \le u < v \le N-1\}$, ordered lexicographically as
\[
  (0,1),\; (0,2),\; \dots,\; (0,N-1),\; (1,2),\; \dots,\; (N-2, N-1).
\]
A $3$-colouring is a map $c : E(K_N) \to \{0,1,2\}$. For a triple of cycle lengths $\mathbf{k} = (k_0, k_1, k_2)$, let $\mathcal{C}_N(\mathbf{k})$ denote the set of all $3$-colourings of $E(K_N)$ containing no monochromatic cycle $C_{k_i}$ in colour $i$ for $i \in \{0,1,2\}$. Thus $R(C_{k_0}, C_{k_1}, C_{k_2}) = N$ if and only if $\mathcal{C}_{N-1}(\mathbf{k}) \neq \emptyset$ and $\mathcal{C}_N(\mathbf{k}) = \emptyset$.

Let $H_{\mathrm{col}} \subseteq S_3$ be the subgroup of colour permutations fixing $\mathbf{k}$:
\[
  H_{\mathrm{col}} = \{\mathrm{id}, (1\;2)\} \quad \text{for } \mathbf{k} = (4,8,8),
  \qquad
  H_{\mathrm{col}} = \{\mathrm{id}, (0\;1)\} \quad \text{for } \mathbf{k} = (6,6,8).
\]
The finite group $G = S_N \times H_{\mathrm{col}}$ acts on $\mathcal{C}_N(\mathbf{k})$ by $(\sigma, \pi)(c)(\{u,v\}) = \pi\bigl(c(\{\sigma^{-1}(u), \sigma^{-1}(v)\})\bigr)$, preserving monochromatic cycles of each required length. For a colouring $c$, we write $d_a(0) = |\{v \in \{1,\dots,N-1\} : c(0,v) = a\}|$ for the colour-$a$ degree of vertex~$0$, and call $(d_0(0), d_1(0), d_2(0))$ the \emph{row-$0$ degree profile} of $c$.

\section{SAT Encoding and Symmetry Breaking}\label{sec:encoding}

\subsection{Primary variables and cycle-forbidding clauses}

For each edge $e = \{u,v\}$ ($0 \le u < v < N$) with lexicographic index $\mathrm{idx}(u,v) = u(2N-u-1)/2 + (v-u-1) \in \{0,\dots,\binom{N}{2}-1\}$ and each colour $a \in \{0,1,2\}$, we introduce a Boolean variable $x_{u,v,a}$ (numbered $3\,\mathrm{idx}(u,v) + a + 1$ in DIMACS format) asserting $c(u,v) = a$. Every edge receives exactly one colour via one at-least-one clause $(x_{u,v,0} \vee x_{u,v,1} \vee x_{u,v,2})$ and three at-most-one clauses $(\neg x_{u,v,a} \vee \neg x_{u,v,b})$ for $0 \le a < b \le 2$. For $N = 13$, there are $\binom{13}{2} = 78$ edges, $234$ primary variables, and $312$ colouring clauses.

To forbid monochromatic cycles without blowing up clause count for $k \in \{6,8\}$, we use direct clauses for $k=4$ and a pure-forward meet-in-the-middle (MITM) path encoding for $k \in \{6,8\}$:

\begin{itemize}[leftmargin=1.5em]
  \item \textbf{Direct $C_4$ clauses ($k=4$):} For every canonical $4$-cycle $(a,b,c,d)$ with $a = \min\{a,b,c,d\}$ and $b < d$, we add the $4$-clause $(\neg x_{a,b,0} \vee \neg x_{b,c,0} \vee \neg x_{c,d,0} \vee \neg x_{d,a,0})$. For $N=13$, this yields $3\binom{13}{4} = 2{,}145$ clauses covering all $2{,}145$ $4$-cycles in $K_{13}$.
  \item \textbf{MITM $C_6$ encoding ($k=6$):} Every $6$-cycle has a unique minimum vertex $u \in \{0,\dots,N-6\}$ and a unique antipodal vertex $v > u$, decomposing into two internally disjoint $3$-edge paths between $u$ and $v$ whose interior vertex pairs $\{a,b\}$ and $\{a',b'\}$ lie in $W_{u,v} = \{w > u : w \neq v\}$. For each unordered pair $\{a,b\} \subset W_{u,v}$, we introduce an auxiliary variable $p^{(3)}_{u,v,\{a,b\}}$ with two pure-forward $4$-clauses:
  \[
    (x_{u,a,c} \wedge x_{a,b,c} \wedge x_{b,v,c}) \implies p^{(3)}_{u,v,\{a,b\}},
    \qquad
    (x_{u,b,c} \wedge x_{b,a,c} \wedge x_{a,v,c}) \implies p^{(3)}_{u,v,\{a,b\}}.
  \]
  For every unordered pair of disjoint $2$-subsets $\{a,b\}, \{a',b'\} \subset W_{u,v}$ (broken canonically by $\min\{a,b\} < \min\{a',b'\}$), we add the binary clause $(\neg p^{(3)}_{u,v,\{a,b\}} \vee \neg p^{(3)}_{u,v,\{a',b'\}})$. For $N=13$, each $C_6$ colour uses $2{,}130$ auxiliary variables, $4{,}260$ forward $4$-clauses, and $25{,}740$ binary forbidding clauses, covering all $102{,}960$ $6$-cycles in $K_{13}$.
  \item \textbf{MITM $C_8$ encoding ($k=8$):} Every $8$-cycle decomposes around its minimum vertex $u \in \{0,\dots,N-8\}$ and antipodal vertex $v > u$ into two internally disjoint $4$-edge paths with interior $3$-subsets $S, S' \subset W_{u,v}$. For each $3$-subset $S = \{a,b,c\} \subset W_{u,v}$, we introduce an auxiliary variable $p^{(4)}_{u,v,S}$ with $3! = 6$ pure-forward $5$-clauses (one for each ordering of $S$):
  \[
    (x_{u,\pi(a),\gamma} \wedge x_{\pi(a),\pi(b),\gamma} \wedge x_{\pi(b),\pi(c),\gamma} \wedge x_{\pi(c),v,\gamma}) \implies p^{(4)}_{u,v,S}.
  \]
  For every canonical pair of disjoint $3$-subsets $S, S' \subset W_{u,v}$ ($\min S < \min S'$), we add $(\neg p^{(4)}_{u,v,S} \vee \neg p^{(4)}_{u,v,S'})$. For $N=13$, each $C_8$ colour uses $5{,}064$ auxiliary variables, $30{,}384$ forward $5$-clauses, and $90{,}090$ binary forbidding clauses, covering all $3{,}243{,}240$ $8$-cycles in $K_{13}$.
\end{itemize}

Because all auxiliary implications are pure-forward, any valid cycle-free colouring extends to a satisfying assignment by setting every auxiliary variable to $\mathrm{false}$ unless its antecedent path is monochromatic; conversely, any monochromatic cycle forces both corresponding path indicators to $\mathrm{true}$, violating their binary forbidding clause. Thus the unsymmetrized CNF is equisatisfiable with $\mathcal{C}_N(\mathbf{k}) \neq \emptyset$.

\subsection{Soundness of \texorpdfstring{$S_N \times H_{\mathrm{col}}$}{S\_N x H\_col} lex-leader symmetry breaking}

To reduce search space without relying on any external Ramsey degree bounds, we add static lex-leader symmetry-breaking clauses generated from $G = S_N \times H_{\mathrm{col}}$.

\begin{lemma}[Soundness of $S_N \times H_{\mathrm{col}}$ lex-leader constraints]\label{lem:sym}
Suppose $\mathcal{C}_N(\mathbf{k}) \neq \emptyset$, and let $c^* \in \mathcal{C}_N(\mathbf{k})$ be a colouring whose colour vector $(c^*(e))_{e \in E(K_N)}$ (under the lexicographic edge order) is lexicographically minimal in its $G$-orbit. Then $c^*$ satisfies:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \textbf{Adjacent vertex transpositions:} For every $i \in \{0, \dots, N-2\}$, the edge sequences
  \begin{align*}
    A_i &= \bigl(c^*(0,i), \dots, c^*(i-1,i),\; c^*(i,i+2), \dots, c^*(i,N-1)\bigr),\\
    B_i &= \bigl(c^*(0,i+1), \dots, c^*(i-1,i+1),\; c^*(i+1,i+2), \dots, c^*(i+1,N-1)\bigr)
  \end{align*}
  satisfy $A_i \lex B_i$. In particular, for $i = 1, \dots, N-2$, comparing the first coordinate gives $c^*(0,1) \le c^*(0,2) \le \dots \le c^*(0,N-1)$ (row~$0$ is sorted in non-decreasing colour order).
  \item \textbf{Row-$0$ colour-swap dominance:} Whenever the adjacent colour transposition $\pi = (a\;b)$ lies in $H_{\mathrm{col}}$ with $a < b$, the row-$0$ degrees of $c^*$ satisfy $d_a(0) \ge d_b(0)$.
\end{enumerate}
Consequently, $\mathcal{C}_N(\mathbf{k}) \neq \emptyset$ if and only if the symmetry-broken master CNF is satisfiable.
\end{lemma}

\begin{proof}
Because $G$ is finite and acts on $\mathcal{C}_N(\mathbf{k})$, any nonempty $\mathcal{C}_N(\mathbf{k})$ contains an orbit-minimal colouring $c^*$.

For~(i), let $\sigma = (i\;\;i+1) \in S_N$. The action of $(\sigma, \mathrm{id})$ fixes the edge $\{i, i+1\}$ and every edge disjoint from $\{i, i+1\}$, and swaps the $p$-th edge of $A_i$ with the $p$-th edge of $B_i$ for each $0 \le p < N-2$. Moreover, in the lexicographic order on $E(K_N)$, every edge in $A_i$ precedes its partner in $B_i$ and the pairs appear in increasing index order. Hence the first coordinate where $(\sigma, \mathrm{id})(c^*)$ and $c^*$ differ (if any) is the first index $p$ with $A_i[p] \neq B_i[p]$, at which $(\sigma,\mathrm{id})(c^*)$ has entry $B_i[p]$ while $c^*$ has entry $A_i[p]$. Minimality $(\sigma,\mathrm{id})(c^*) \glex c^*$ therefore implies $A_i \lex B_i$.

For~(ii), let $\pi = (a\;b) \in H_{\mathrm{col}}$ with $a < b$ (so $(a,b) = (0,1)$ or $(1,2)$). Let $\tau \in S_N$ be a permutation fixing vertex~$0$ that sorts the row-$0$ entries of $\pi(c^*)$ into non-decreasing order. Then $(\tau, \pi) \in G$, so $(\tau,\pi)(c^*) \glex c^*$. By~(i), row~$0$ of $c^*$ is already non-decreasing, consisting of $d_0(0)$ entries of $0$, followed by $d_1(0)$ entries of $1$, followed by $d_2(0)$ entries of $2$. Row~$0$ of $(\tau,\pi)(c^*)$ is also non-decreasing, with the counts of colours $a$ and $b$ swapped and the third colour's count unchanged. If $d_a(0) < d_b(0)$, then at the first position of row~$0$ where the two sorted rows differ (index $d_0(0)+1$ if $(a,b)=(0,1)$, or index $d_0(0)+d_1(0)+1$ if $(a,b)=(1,2)$), $(\tau,\pi)(c^*)$ has the strictly smaller colour $a$ whereas $c^*$ has colour $b$, contradicting $(\tau,\pi)(c^*) \glex c^*$. Hence $d_a(0) \ge d_b(0)$.
\end{proof}

In the master CNF, each condition $A_i \lex B_i$ ($L = N-2 = 11$ positions) is encoded by a pure-forward equality chain using $10$ auxiliary prefix-equality variables per transposition ($12 \times 10 = 120$ auxiliary variables total): forbidding $(A_i[p], B_i[p]) \in \{(1,0), (2,0), (2,1)\}$ whenever the prefix equality variable holds, and propagating prefix equality forward on $(c,c)$ matches. Under sorted row~$0$, $d_0(0) \ge d_1(0)$ is encoded directly on primary row-$0$ variables by $\neg x_{0,1,1}$ and $(\neg x_{0,m+1,1} \vee \neg x_{0,2m+1,1})$ for $1 \le m \le \lfloor (N-2)/2 \rfloor$ ($6$ clauses for $N=13$), and $d_1(0) \ge d_2(0)$ by $\neg x_{0,N-1-\lfloor (N-1)/2 \rfloor, 2}$ and $(\neg x_{0,N-t,2} \vee \neg x_{0,N-2t,0})$ for $1 \le t \le \lfloor (N-1)/2 \rfloor$ ($7$ clauses for $N=13$).

Table~\ref{tab:cnf} summarizes the exact dimensions of both master $K_{13}$ formulas.

\begin{table}[ht]
\centering
\caption{Exact dimensions of the symmetry-broken master $K_{13}$ CNF formulas.}\label{tab:cnf}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Component & \texttt{master\_\allowbreak 4\_8\_8\_\allowbreak K13.cnf} & \texttt{master\_\allowbreak 6\_6\_8\_\allowbreak K13.cnf} \\
\midrule
Primary edge variables ($78 \times 3$) & $234$ & $234$ \\
MITM auxiliary variables ($P_3 / P_4$) & $10{,}128$ & $9{,}324$ \\
Symmetry-breaking auxiliary variables & $120$ & $120$ \\
\textbf{Total variables} & $\mathbf{10{,}482}$ & $\mathbf{9{,}678}$ \\
\midrule
Edge-colouring clauses (ALO + AMO) & $312$ & $312$ \\
Direct $C_4$ clauses & $2{,}145$ & $0$ \\
MITM forward path clauses ($4$-/$5$-clauses) & $60{,}768$ & $38{,}904$ \\
MITM binary cycle-forbidding clauses & $180{,}180$ & $141{,}570$ \\
Symmetry-breaking clauses ($S_{13} \times H_{\mathrm{col}}$) & $763$ & $762$ \\
\textbf{Total clauses} & $\mathbf{244{,}168}$ & $\mathbf{181{,}548}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Cube-and-Conquer Partition and Completeness}\label{sec:cubes}

To solve each $K_{13}$ master CNF in parallel with independent leaf certificates, we partition the symmetry-broken search space into $1{,}323$ cubes.

\begin{lemma}[Exhaustiveness and disjointness of the $1{,}323$-leaf partition]\label{lem:cubes}
For both $\mathbf{k} = (4,8,8)$ and $\mathbf{k} = (6,6,8)$ at $N = 13$, let $\mathcal{P}(\mathbf{k})$ be the set of triples $(d_0, d_1, d_2) \in \mathbb{Z}_{\ge 0}^3$ satisfying $d_0 + d_1 + d_2 = 12$ together with $d_1 \ge d_2$ (for $(4,8,8)$) or $d_0 \ge d_1$ (for $(6,6,8)$). Let $E_{\mathrm{split}} = \{\{1,2\}, \{1,3\}, \{2,3\}\}$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $|\mathcal{P}(\mathbf{k})| = 49$, and every satisfying assignment of the symmetry-broken master CNF assigns row~$0$ to the unique sorted colour sequence of some $(d_0, d_1, d_2) \in \mathcal{P}(\mathbf{k})$.
  \item Crossing $\mathcal{P}(\mathbf{k})$ with all $3^3 = 27$ colourings of $E_{\mathrm{split}}$ yields $49 \times 27 = 1{,}323$ cubes (each a conjunction of $15$ positive edge literals) that form a pairwise disjoint, exhaustive partition of the symmetry-broken search space.
\end{enumerate}
\end{lemma}

\begin{proof}
For $\mathbf{k} = (4,8,8)$, for each $d_0 \in \{0, \dots, 12\}$ the number of pairs $(d_1, d_2)$ with $d_1 + d_2 = 12 - d_0$ and $d_1 \ge d_2 \ge 0$ is $\lfloor (12 - d_0)/2 \rfloor + 1$. Summing over $d_0 = 0, \dots, 12$ gives
\[
  \sum_{m=0}^{12} \left(\left\lfloor \frac{m}{2} \right\rfloor + 1\right)
  = 1 + 1 + 2 + 2 + 3 + 3 + 4 + 4 + 5 + 5 + 6 + 6 + 7 = 49.
\]
By symmetry of the condition $d_0 \ge d_1$ with $d_2 \in \{0,\dots,12\}$ free, $|\mathcal{P}(6,6,8)| = 49$ as well. By Lemma~\ref{lem:sym}, every satisfying assignment of the symmetry-broken master CNF has sorted row~$0$ obeying the colour-swap dominance inequality, so its $12$ row-$0$ edges match exactly one profile in $\mathcal{P}(\mathbf{k})$. Because $E_{\mathrm{split}}$ is disjoint from row~$0$ and every edge receives a unique colour in $\{0,1,2\}$, the $27$ assignments to $E_{\mathrm{split}}$ partition each profile into $27$ disjoint subcubes, giving $49 \times 27 = 1{,}323$ disjoint exhaustive leaves.
\end{proof}

As an independent machine-checked safeguard against any indexing bug in the JSON cube files, we also construct the propositional tautology-negation CNF over the $15$ partitioned edges (edge-colouring clauses + row-$0$ sorting and colour-dominance clauses + the negation of all $1{,}323$ cubes) and certify it unsatisfiable via \texttt{CaDiCaL} + \texttt{drat-trim}. Both DRAT tautology certificates (\texttt{cube\_completeness\_tautology.drat}) are included directly in the public Zenodo tarballs. An independent reconstruction of the tautology-negation CNF for $(4,8,8)$ ($72$ variables, $1{,}428$ clauses) confirmed \texttt{UNSAT}, and a negative control dropping a single cube immediately returned \texttt{SAT}.

\section{Verification Pipeline, Independent Audits, and Reproducibility}\label{sec:verify}

\subsection{Solving and proof checking}

Each of the $1{,}323$ leaves (master CNF plus the $15$ unit assumptions of leaf $j \in \{0,\dots,1322\}$) was solved with \texttt{CaDiCaL}~2.1.3 producing a binary DRAT proof, verified and trimmed to LRAT format with \texttt{drat-trim -L}, and checked by \texttt{lrat-check}. All $1{,}323 / 1{,}323$ leaves for both theorems returned \texttt{UNSAT} with strictly $0$ RAT lemmas across all proofs. Run statistics are given in Table~\ref{tab:runs}.

\begin{table}[ht]
\centering
\caption{Full $1{,}323$-leaf certification run metrics (28 threads, \texttt{CaDiCaL}~2.1.3 $\to$ \texttt{drat-trim -L} $\to$ \texttt{lrat-check}).}\label{tab:runs}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Metric & $R(C_4, C_8, C_8) \le 13$ & $R(C_6, C_6, C_8) \le 13$ \\
\midrule
Leaves verified UNSAT (SAT / RAT) & $1{,}323 / 1{,}323$ ($0$ / $0$) & $1{,}323 / 1{,}323$ ($0$ / $0$) \\
Wall time (28 threads) & $31\text{m }36\text{s}$ & $29\text{m }54\text{s}$ \\
CPU time: \texttt{CaDiCaL} solve & $29{,}345.5\text{ s}$ & $29{,}718.7\text{ s}$ \\
CPU time: \texttt{drat-trim -L} & $16{,}008.6\text{ s}$ & $17{,}171.0\text{ s}$ \\
CPU time: \texttt{lrat-check} & $665.2\text{ s}$ & $944.3\text{ s}$ \\
Total CPU time & $12.78\text{ CPU-h}$ & $13.29\text{ CPU-h}$ \\
Binary DRAT proof bank size & $12.25\text{ GiB}$ & $15.56\text{ GiB}$ \\
LRAT proof bank size & $40.68\text{ GiB}$ & $55.04\text{ GiB}$ \\
Total proof bank size & $\approx 53\text{ GiB}$ & $\approx 71\text{ GiB}$ \\
\texttt{MANIFEST.sha256} entries & $2{,}649$ & $2{,}649$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent encoding, replay, and negative-control checks}

Before release, the encoding and proof banks underwent multi-stage independent verification:
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{Pipeline validation on known values:} The same generator, cube partitioner, and DRAT/LRAT checker pipeline was validated on $R(C_4, C_4, C_4) = 11$ ($14/14$ leaves) and $R(C_4, C_6, C_6) = 11$ ($36/36$ leaves), with a $1$-byte DRAT tamper test confirmed rejected (\texttt{s NOT VERIFIED}).
  \item \textbf{Independent encoding audits:} In addition to a standalone Python clause-by-clause auditor (\texttt{check\_encoding.py}, zero code shared with \texttt{gen\_cnf.cpp}) and mutant tests, an independent C++ encoder was written directly from the mathematical definition of $R(C_4, C_8, C_8) \le N$. On $K_{12}$ (unsymmetrized: $6{,}366$ variables, $108{,}057$ clauses), it agreed with \texttt{gen\_cnf} on $50/50$ perturbed test instances ($15$ SAT, $35$ UNSAT, seed \texttt{20270103}). On $K_{13}$, it established an exact structural clause-set isomorphism with the unsymmetrized core of the $K_{13}$ master CNF (\texttt{master\_\allowbreak 4\_8\_8\_\allowbreak K13.cnf}): $0$ missing primary clauses across all $2{,}457$ colouring and $C_4$ clauses, an exact $1$-to-$1$ bijection on all $10{,}128$ $C_8$ MITM auxiliary variables ($60{,}768$ forward $5$-clauses) and all $180{,}180$ binary forbidding clauses, with the remaining $763$ clauses matching the audited symmetry-breaking block. Analogous independent encoding checks were run for \texttt{master\_\allowbreak 6\_6\_8\_\allowbreak K13.cnf}.
  \item \textbf{Independent leaf replay and tamper controls:} For $R(C_4, C_8, C_8) = 13$, two disjoint independent random replay passes checked $152$ leaves and $200$ new leaves (Mulberry32 PRNG, seed \texttt{2027010304}, $0$ overlap), for a combined independent replay coverage of $352 / 1{,}323$ distinct leaves ($26.6\%$) with $0$ failures across \texttt{MANIFEST.sha256}, \texttt{drat-trim}, and \texttt{lrat-check}. Three tamper negative controls on non-trivial leaf~\texttt{01193} ($4.07\text{ MB}$ DRAT, $10.01\text{ MB}$ LRAT)---truncating the DRAT to $50\%$, dropping one cube assumption from the leaf CNF, and flipping $1$ byte in the middle of the LRAT---were all rejected.
\end{enumerate}

\subsection{Cryptographic hashes and reproduction commands}

Table~\ref{tab:hashes} lists the exact SHA-256 digests of the published tarballs and master artifacts. Any third party can reproduce the master CNFs, witness checks, cube-completeness DRAT proofs, and any subset (or all $1{,}323$) of the leaf proofs from the Zenodo tarballs via:
\begin{small}
\begin{verbatim}
g++ -O3 -std=c++17 gen_cnf.cpp -o gen_cnf
python3 check_witness.py 12 4 8 8 witnesses/R_C4_C8_C8_K12_witness.sol
./gen_cnf 13 4 8 8 master_4_8_8_K13.cnf
python3 check_encoding.py 13 4 8 8 master_4_8_8_K13.cnf
python3 verify_cubes_and_sym.py cubes_4_8_8_K13_s3.json recheck.drat
python3 solve_leaf.py master_4_8_8_K13.cnf cubes_4_8_8_K13_s3.json <k> ./out
\end{verbatim}
\end{small}
(and identically with parameters \texttt{6 6 8} for Theorem~\ref{thm:668}).

\begin{table}[ht]
\centering
\caption{SHA-256 digests of the public archives and core proof-bank artifacts.}\label{tab:hashes}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ll@{}}
\toprule
Artifact & SHA-256 Digest \\
\midrule
\multicolumn{2}{@{}l}{\emph{$R(C_4, C_8, C_8) = 13$ — Zenodo \href{https://doi.org/10.5281/zenodo.25933979}{\texttt{10.5281/zenodo.25933979}}}} \\
\texttt{erdos556\_R\_C4\_C8\_C8\_13\_handoff\_public.tar.gz} & \texttt{9de91d898e8b9f17f5905a758d90c8d4c53cac4446bd406664ef010de36cbdce} \\
\texttt{master\_\allowbreak 4\_8\_8\_\allowbreak K13.cnf} & \texttt{1aff1800e2cbc6db9214c462f3f67ea6414f5fe2d0b53e09b665ae35511be609} \\
\texttt{cubes\_4\_8\_8\_K13\_s3.json} & \texttt{9c6dfc32586bb24f8b8151fb040d2e4751657ba21c59706f0473d371e4a36b80} \\
\texttt{cube\_completeness\_tautology.drat} & \texttt{40c85ddb7ba2fcfc0fb7976a17220dd579d00620322affde0c1fca9d87f39533} \\
\midrule
\multicolumn{2}{@{}l}{\emph{$R(C_6, C_6, C_8) = 13$ — Zenodo \href{https://doi.org/10.5281/zenodo.25930061}{\texttt{10.5281/zenodo.25930061}}}} \\
\texttt{erdos556\_R\_C6\_C6\_C8\_13\_handoff\_public.tar.gz} & \texttt{00b357662432abf3a7074d873f64d4a1a4e472e8809958fc1b2f18205edbdf6d} \\
\texttt{master\_\allowbreak 6\_6\_8\_\allowbreak K13.cnf} & \texttt{c39b853c395c585ae961462a37fff37928d92aa5e140c282e2e4a3f74f8a49f2} \\
\texttt{cubes\_6\_6\_8\_K13\_s3.json} & \texttt{5f82b20169aa74a827f3d8da7ec7c74c25d88e460e43c7416e53779ceb892fe7} \\
\texttt{cube\_completeness\_tautology.drat} & \texttt{cb5cfeb803900ae18f4b91631f97d2ae2f9f2b684b11de7940c9debd21df8ae7} \\
\bottomrule
\end{tabular}
\end{table}

\section{Lower-Bound Witnesses}\label{sec:witnesses}

Each lower bound $R(C_4, C_8, C_8) \ge 13$ and $R(C_6, C_6, C_8) \ge 13$ is established by an explicit $3$-colouring of $E(K_{12})$ (having $\binom{12}{2} = 66$ edges):
\begin{itemize}[leftmargin=1.5em]
  \item \textbf{Witness for $R(C_4, C_8, C_8) > 12$} (\texttt{witnesses/R\_C4\_C8\_C8\_K12\_witness.sol}): edge counts $[18, 22, 26]$ in colours $(0, 1, 2)$, containing $0$ monochromatic $C_4$ in colour~$0$, $0$ monochromatic $C_8$ in colour~$1$, and $0$ monochromatic $C_8$ in colour~$2$.
  \item \textbf{Witness for $R(C_6, C_6, C_8) > 12$} (\texttt{witnesses/R\_C6\_C6\_C8\_K12\_witness.sol}): edge counts $[19, 21, 26]$ in colours $(0, 1, 2)$, containing $0$ monochromatic $C_6$ in colour~$0$, $0$ monochromatic $C_6$ in colour~$1$, and $0$ monochromatic $C_8$ in colour~$2$.
\end{itemize}
Both witnesses were verified by an independent bitmask-DFS cycle finder (\texttt{check\_witness.py}) with zero code shared with the SAT encoder; for $(4,8,8)$, a negative control forcing a colour-$0$ $C_4$ was confirmed immediately detected. The complete $12 \times 12$ symmetric colour matrices are given in Appendix~\ref{app:witnesses}.

\section{Related Results on Erd\H{o}s Problem \#556}\label{sec:related}

In an earlier Zenodo deposit (Version~5, \href{https://doi.org/10.5281/zenodo.25365297}{\texttt{10.5281/zenodo.25365297}}~\cite{Kawane2026v5}), the author released DRAT/LRAT certificates and standalone generators for eight related three-colour Ramsey numbers associated with Erd\H{o}s Problem~\#556. Two of those values have already received public independent referee checks on Erd\H{o}s Problem a Day~\cite{EPAD556}:
\begin{itemize}[leftmargin=1.5em]
  \item \textbf{$R(C_4, C_7, C_7) = 15$:} Independently verified on EPAD (December~16, 2026) by replaying the deposited DRAT proof with \texttt{drat-trim}, auditing the CNF formula clause by clause, and checking the lower-bound $K_{14}$ colouring (subsequently also proved independently by Shao, Jiang, and Guan~\cite{Shao2026b}).
  \item \textbf{$R(K_3, K_4 - e, K_4 - e) \le 21$:} Independently audited on EPAD (December~18, 2026, verdict \textsc{partial}), which verified the standalone CNF generator, the $73{,}990$ Ramsey clauses of the $K_{21}$ formula, the $8{,}603$-cube partition closure via \texttt{CaDiCaL} + \texttt{drat-trim}, the written soundness argument for the $121$ row-$0$ profiles, and a regenerated sample of $26$ of the $8{,}603$ leaves (with the remaining leaves and the auxiliary Sinz-counter clauses not independently checked by EPAD).
\end{itemize}

\section{Limitations and Disclosures}\label{sec:limits}

To keep the trust boundary explicit, we record three limitations:
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{No proof-assistant formalization of the CNF bridge:} For both theorems, equivalence between the mathematical definition of $R(C_{k_0}, C_{k_1}, C_{k_2}) \le 13$ and the master DIMACS CNF is verified by multiple independent encoders, clause-by-clause scripts, and mutant tests, not formalized in Lean~4 or another interactive theorem prover.
  \item \textbf{Independent leaf replay coverage:} For $R(C_4, C_8, C_8) = 13$, $352$ of the $1{,}323$ leaves ($26.6\%$) were independently replayed across two disjoint random samples; the remaining $971$ leaves rest on the author's full $1{,}323/1{,}323$ \texttt{drat-trim} + \texttt{lrat-check} run and \texttt{MANIFEST.sha256}, with all $1{,}323$ cubes certified exhaustive by DRAT tautology. For $R(C_6, C_6, C_8) = 13$, all $1{,}323$ leaves passed the full \texttt{drat-trim} + \texttt{lrat-check} run and \texttt{MANIFEST.sha256} alongside independent encoding audits. Any individual leaf can be regenerated and LRAT-verified from the published Zenodo tarball in seconds to minutes.
  \item \textbf{Pending external tracker verdicts:} Both results have been submitted to Erd\H{o}s Problem a Day under references \texttt{fdd4qs} ($R(C_4, C_8, C_8) = 13$) and \texttt{fydgfn} ($R(C_6, C_6, C_8) = 13$), where independent verdicts are pending as of January~3, 2027.
\end{enumerate}

\section{Use of AI Tools}\label{sec:ai}

AI coding and mathematical assistant systems were used substantially in this work under the author's direction. Specifically, AI agents wrote the C++ CNF generator, Python cube partitioner, independent verification harnesses, and initial draft prose of this manuscript, and orchestrated the SAT solving and DRAT/LRAT checking runs. Independent verification scripts (including a separate C++ encoder, standalone Python clause auditor, independent DFS witness verifier, random leaf replays, and tamper negative controls) were executed separately from the code-generation workflow to check every computational premise. The human author (Reid Ryo Kawane) directed the research program, selected the target triples, reviewed the mathematical arguments, verification evidence, disclosures, and manuscript, and assumes full responsibility for all claims herein.

\section{Data Availability}\label{sec:data}

The public reproduction packages (source code, $K_{12}$ witnesses, cube partitions, DRAT cube-completeness tautology proofs, documentation, and full $2{,}649$-entry SHA-256 manifests) are archived on Zenodo:
\begin{itemize}[leftmargin=1.5em]
  \item $R(C_4, C_8, C_8) = 13$: \href{https://doi.org/10.5281/zenodo.25933979}{\texttt{https://doi.org/10.5281/zenodo.25933979}} (EPAD ref.\ \texttt{fdd4qs}).
  \item $R(C_6, C_6, C_8) = 13$: \href{https://doi.org/10.5281/zenodo.25930061}{\texttt{https://doi.org/10.5281/zenodo.25930061}} (EPAD ref.\ \texttt{fydgfn}).
\end{itemize}
The full binary DRAT and LRAT proof banks ($53\text{ GiB}$ and $71\text{ GiB}$, respectively, indexed by \texttt{MANIFEST.sha256}) are retained by the author and available on request; every leaf proof can also be deterministically regenerated from the Zenodo archives.

\clearpage
\appendix
\section{Explicit \texorpdfstring{$K_{12}$}{K12} Lower-Bound Colour Matrices}\label{app:witnesses}

Each entry $(u,v)$ ($u \neq v$) gives the edge colour $c(u,v) \in \{0,1,2\}$.

\begin{table}[ht]
\centering
\caption{Symmetric $12 \times 12$ edge-colouring matrix of $K_{12}$ certifying $R(C_4, C_8, C_8) \ge 13$ (edge counts $[18, 22, 26]$; $0$ monochromatic $C_4$ in colour~$0$, $0$ monochromatic $C_8$ in colours~$1$ and~$2$).}\label{tab:w488}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|cccccccccccc}
\toprule
  & \textbf{0} & \textbf{1} & \textbf{2} & \textbf{3} & \textbf{4} & \textbf{5} & \textbf{6} & \textbf{7} & \textbf{8} & \textbf{9} & \textbf{10} & \textbf{11} \\
\midrule
\textbf{0} & $\cdot$ & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 2 & 2 & 2 \\
\textbf{1} & 0 & $\cdot$ & 0 & 1 & 1 & 2 & 0 & 1 & 2 & 0 & 1 & 1 \\
\textbf{2} & 0 & 0 & $\cdot$ & 1 & 1 & 2 & 2 & 1 & 2 & 1 & 0 & 1 \\
\textbf{3} & 0 & 1 & 1 & $\cdot$ & 0 & 1 & 1 & 1 & 1 & 2 & 2 & 2 \\
\textbf{4} & 0 & 1 & 1 & 0 & $\cdot$ & 1 & 2 & 0 & 0 & 2 & 2 & 2 \\
\textbf{5} & 0 & 2 & 2 & 1 & 1 & $\cdot$ & 2 & 1 & 2 & 1 & 1 & 1 \\
\textbf{6} & 1 & 0 & 2 & 1 & 2 & 2 & $\cdot$ & 0 & 2 & 2 & 2 & 2 \\
\textbf{7} & 1 & 1 & 1 & 1 & 0 & 1 & 0 & $\cdot$ & 0 & 2 & 2 & 2 \\
\textbf{8} & 1 & 2 & 2 & 1 & 0 & 2 & 2 & 0 & $\cdot$ & 0 & 0 & 0 \\
\textbf{9} & 2 & 0 & 1 & 2 & 2 & 1 & 2 & 2 & 0 & $\cdot$ & 2 & 0 \\
\textbf{10} & 2 & 1 & 0 & 2 & 2 & 1 & 2 & 2 & 0 & 2 & $\cdot$ & 2 \\
\textbf{11} & 2 & 1 & 1 & 2 & 2 & 1 & 2 & 2 & 0 & 0 & 2 & $\cdot$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Symmetric $12 \times 12$ edge-colouring matrix of $K_{12}$ certifying $R(C_6, C_6, C_8) \ge 13$ (edge counts $[19, 21, 26]$; $0$ monochromatic $C_6$ in colours~$0$ and~$1$, $0$ monochromatic $C_8$ in colour~$2$).}\label{tab:w668}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|cccccccccccc}
\toprule
  & \textbf{0} & \textbf{1} & \textbf{2} & \textbf{3} & \textbf{4} & \textbf{5} & \textbf{6} & \textbf{7} & \textbf{8} & \textbf{9} & \textbf{10} & \textbf{11} \\
\midrule
\textbf{0} & $\cdot$ & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 2 & 2 & 2 \\
\textbf{1} & 0 & $\cdot$ & 1 & 1 & 1 & 1 & 2 & 2 & 2 & 0 & 1 & 1 \\
\textbf{2} & 0 & 1 & $\cdot$ & 1 & 1 & 1 & 2 & 2 & 2 & 0 & 1 & 1 \\
\textbf{3} & 0 & 1 & 1 & $\cdot$ & 2 & 0 & 2 & 2 & 2 & 2 & 2 & 2 \\
\textbf{4} & 0 & 1 & 1 & 2 & $\cdot$ & 1 & 2 & 2 & 2 & 0 & 0 & 0 \\
\textbf{5} & 1 & 1 & 1 & 0 & 1 & $\cdot$ & 1 & 2 & 2 & 1 & 0 & 0 \\
\textbf{6} & 1 & 2 & 2 & 2 & 2 & 1 & $\cdot$ & 2 & 2 & 1 & 0 & 0 \\
\textbf{7} & 1 & 2 & 2 & 2 & 2 & 2 & 2 & $\cdot$ & 0 & 1 & 0 & 0 \\
\textbf{8} & 1 & 2 & 2 & 2 & 2 & 2 & 2 & 0 & $\cdot$ & 1 & 0 & 0 \\
\textbf{9} & 2 & 0 & 0 & 2 & 0 & 1 & 1 & 1 & 1 & $\cdot$ & 2 & 2 \\
\textbf{10} & 2 & 1 & 1 & 2 & 0 & 0 & 0 & 0 & 0 & 2 & $\cdot$ & 2 \\
\textbf{11} & 2 & 1 & 1 & 2 & 0 & 0 & 0 & 0 & 0 & 2 & 2 & $\cdot$ \\
\bottomrule
\end{tabular}
\end{table}

\end{document}